\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Rui Hao},pdftitle={The vertical growth of a divisor Lambert series at irrational points}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\HH}{\mathbb H}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\W}{\mathcal W}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\FP}{FP}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\allowdisplaybreaks[2]
\begin{document}
\title[Vertical growth of a divisor Lambert series]{The vertical growth of a divisor Lambert series at irrational points}
\author{Rui Hao}
\dedicatory{\upshape This is the fourth paper in the series \emph{Complex Geometry of Integers}.\\Rational approximation governs the growth of a Lambert series near the real axis.}
\begin{abstract}
Let $\beta(n)$ count the ordered factorizations $n=ab$ with $a,b>1$.
For $r>2$ we prove that the Lambert series with coefficients
$\beta(n)n^{r-1}$ has vertical growth exponent $r-1/\mu(x)$ at every irrational
$x$, where $\mu(x)$ is the irrationality exponent. A uniform expansion at
reduced fractions $b/q$ gives a positive lower bound for the normalized
real part at heights $y\le c q^{-2}$. A harmonic measure estimate transfers
the exponent to the vertical line through $x$, including the case
$\mu(x)=2$. We obtain the same growth law for the Laurent finite
part of a meromorphic family of dilated Cauchy kernels.
\end{abstract}
\maketitle

\section{Introduction}

Put $e(w)=\exp(2\pi i w)$ and $\HH=\{w\in\CC:\Im w>0\}$. For the divisor
function $\tau$ set
\[
 \beta(n)=\#\{(a,b)\in\ZZ_{\ge2}^2:ab=n\}
         =\tau(n)-2+\one_{\{n=1\}} .
\]
We study the holomorphic function
\begin{equation}\label{eq:L}
 L_r(w)=\sum_{n\ge1}\beta(n)n^{r-1}\frac{e(nw)}{1-e(nw)}
       =\sum_{m,n\ge1}\beta(n)n^{r-1}e(mnw).
\end{equation}
Both expressions converge normally on compact subsets of $\HH$, locally
uniformly in $r\in\CC$. The Fourier coefficients
$c_r(k)=\sum_{n\mid k}\beta(n)n^{r-1}$ have Dirichlet series
\[
 \sum_{k\ge1}c_r(k)k^{-v}=\zeta(v)\bigl(\zeta(v-r+1)-1\bigr)^2
 \qquad (\Re v>\max(1,\Re r)).
\]
The double pole for real $r>2$ produces a logarithm at the origin.
At rational points the dependence of its coefficient on the denominator
determines the growth at nearby irrational points.

For $x\in\RR\setminus\QQ$ let
\[
 \mu(x)=\sup\{\nu: |x-b/q|<q^{-\nu}
             \text{ for infinitely many reduced }b/q,\ q>0\}.
\]
Dirichlet approximation gives $\mu(x)\ge2$. We use $1/\infty=0$ and
$\log 0=-\infty$.

\begin{theorem}\label{th:main}
For real $r>2$ and every irrational $x$,
\begin{equation}\label{eq:main}
 \limsup_{T\to\infty}\frac{\log |L_r(x+i/T)|}{\log T}
       =r-\frac1{\mu(x)} .
\end{equation}
\end{theorem}

The exponent is $r-1/2$ for $\mu(x)=2$ and $r$ for Liouville numbers.
The latter value also occurs at rationals, where the leading term has
size $T^r\log T$. Proposition~\ref{prop:rational} gives the two-term
expansion there. Theorem~\ref{th:W} gives the corresponding
result for a regularized sum of dilates.

\subsection{Relation to earlier work}
Bettin and Conrey \cite[Lemma 2]{BC} give the polar part and functional
equation of the Estermann function. Its specialization to the additive
twist of $\tau$ supplies the double pole used here. Dorigoni and
Kleinschmidt \cite[\S\S 2--3]{DK} study Lambert series near roots of unity
and the family $\sum_{j,k\ge1}j^{-\alpha}k^{-\beta}Q^{jk}$.
Setting $\alpha=\beta=1-r$ gives the inner series with
coefficients $\tau(n)n^{r-1}$ in \eqref{eq:L} at $Q=e(mw)$.
Our estimates retain the correction to $\tau$ and sum over every $m$.

For a noncuspidal modular form of weight $k$, Pastor's estimates
\cite[Lemmas 8 and 9 in the preprint]{P} relate vertical growth to
approximation by noncuspidal rationals. For a classical Eisenstein series
of even weight $k\ge4$ on the full modular group the exponent is
$k(1-1/\mu(x))$. Here the rational twist at frequency $m$ has reduced
denominator $H=q/\gcd(q,m)$ and double-pole coefficient $H^{-1}$. We
obtain the uniform bound
\[
 T^{-r}\Re L_r(b/q+i/T)\gg_r q^{-1}
 \qquad (T\ge A_r q^2).
\]
At a convergent $b/q$ the horizontal displacement from $x$ can be
comparable to $1/T$. Subharmonicity on a fixed rectangle after
rescaling transfers a hypothetical improvement on the vertical line
to all such displacements. This step uses the modulus of the
holomorphic function.

\section{Bounds on compact sets above an irrational point}

Write $\|t\|$ for the distance from $t$ to $\ZZ$. Implied constants
may depend on the fixed real number $r>2$.

\begin{lemma}\label{lem:hyp}
If $(a,q)=1$, $q\ge1$, and $|\alpha-a/q|\le q^{-2}$, then, for $Y\ge1$,
\[
 \left|\sum_{n\le Y}\tau(n)e(n\alpha)\right|
       \ll (Y/q+\sqrt Y+q)\log(2Yq).
\]
\end{lemma}

\begin{proof}
With $J=\lfloor\sqrt Y\rfloor$, the hyperbola identity expresses the
sum as twice the sum over $j\le J$, $k\le Y/j$ of $e(jk\alpha)$, less
the sum over $j,k\le J$. Each row in either region is bounded by
$\min(Y/j,1/(2\|j\alpha\|))$, with the first bound used at integers.
For $q=1$ sum $Y/j$ directly. For $q\ge2$ split $1\le j\le J$
into consecutive blocks of length $D=\lfloor q/2\rfloor$, possibly
shortening the last block. Since $\|h\alpha\|\ge 1/q-h/q^2\ge1/(2q)$
for $1\le h\le D$, the points in a block are $1/(2q)$-separated
modulo one. In the first block they are also separated from zero.
Summing by distance from zero costs $O(q\log(2q))$ per block, apart
from a single closest point in each block after the first. In the block
starting at $kD+1$, $k\ge1$, this point costs $O(Y/(kq))$.
Adding over the $O(1+J/q)$ blocks proves the estimate.
\end{proof}

\begin{lemma}\label{lem:abs}
For $U>0$ one has
\[
 \sum_{n\ge1}\tau(n)n^{r-1}\exp(-cn/U)
 \ll_{r,c} U^r\log(2+U) \qquad(c>0).
\]
In particular, uniformly in $u\in\RR$ and $0<y\le1$,
\begin{equation}\label{eq:abs}
 |L_r(u+iy)|+y|L'_r(u+iy)|\ll_r y^{-r}\log(2/y).
\end{equation}
\end{lemma}

\begin{proof}
For $U\ge1$, sum first to $U$ and then over the intervals
$(2^jU,2^{j+1}U]$, using $\sum_{n\le Y}\tau(n)\le Y(1+\log Y)$.
For $U<1$ the sum is $O_{r,c}(\exp(-c/(2U)))$ by splitting the exponential
into two equal factors. Apply the resulting estimate with $U=1/(my)$
and sum $m^{-r}$. The derivative introduces $2\pi mny$ in absolute value
after multiplication by $y$, which is absorbed by halving the exponential rate.
\end{proof}

\begin{proposition}\label{prop:upper}
For $x\in\RR\setminus\QQ$, $K\Subset\HH$ and $\epsilon>0$,
\[
 \sup_{\xi\in K}|T^{-r} L_r(x+\xi/T)|
      \ll_{x,K,r,\epsilon} T^{-1/\mu(x)+\epsilon}\qquad(T\ge2).
\]
\end{proposition}

\begin{proof}
The case $\mu(x)=\infty$ follows from \eqref{eq:abs}. Otherwise fix
$\lambda>\mu(x)-1$ and set $\delta=1/(1+\lambda)<1/2$. The definition
of $\mu$ gives $\|kx\|\gg_{x,\lambda} k^{-\lambda}$ for all $k\ge1$,
by reducing the approximating fractions and absorbing finitely many
exceptions into the constant.

For $m\le T^\delta$ take $N=\lfloor T^{1-\delta}\rfloor$ and choose
a reduced $a/q$ with $q\le N$, $|mx-a/q|\le1/(qN)$.
Then $(qm)^{-\lambda}\ll\|qmx\|\le N^{-1}$, and hence
\[
 T^\delta/m\ll q\le T^{1-\delta}.
\]
Put $U=T/m$. For $Y\le U$, the three terms $Y/q,\sqrt Y,q$ in
Lemma~\ref{lem:hyp} are all $O(T^{1-\delta})$. For $Y>U$ one can
multiply this bound by $Y/U$. The correction from $\tau$ to $\beta$
costs $O(1+\|mx\|^{-1})=O(T^{1-\delta})$ by the geometric sum formula.
We deduce, for $Y\ge1$,
\[
 \left|\sum_{n\le Y}\beta(n)e(mnx)\right|
 \ll T^{1-\delta}(1+Y/U)
     \bigl(\log(2T)+\log(1+Y/U)\bigr).
\]
For $\xi\in K$ the derivative of $t^{r-1}e(\xi t/U)$ has modulus at most
$C_K t^{r-2}(1+t/U)\exp(-c_K t/U)$. Partial summation and $t=Uv$ give
\begin{align*}
 T^{-r}\left|\sum_{n\ge1}\beta(n)n^{r-1}e(mn(x+\xi/T))\right|
 &\ll T^{-r} T^{1-\delta}U^{r-1}\log(2T)\\
 &= T^{-\delta}m^{1-r}\log(2T).
\end{align*}
The series of these bounds converges in $m$ since $r>2$.
Lemma~\ref{lem:abs} bounds the normalized contribution of $m>T^\delta$
by $O(T^{-\delta(r-1)}\log(2T))$. Taking $\lambda$ sufficiently close
to $\mu(x)-1$ proves the assertion.
\end{proof}

\section{A uniform expansion at rational points}

Let $\gamma$ be Euler's constant and $\psi=\Gamma'/\Gamma$. We first
establish estimates for the additive twists of $\beta$. The factor $H$
in the estimate below comes from completing both residue sums before
taking absolute values.

\begin{lemma}\label{lem:est}
For coprime integers $b,H$ with $H\ge1$, put
\[
 D_\beta(v,b/H)=\sum_{n\ge1}\beta(n)e(bn/H)n^{-v}
 \qquad(\Re v>1).
\]
This function extends meromorphically to $\CC$ with only a double pole
at $1$. Its polar part is
\begin{equation}\label{eq:pole}
 \frac1H\left(\frac1{(v-1)^2}
     +\frac{2\gamma-2\log H}{v-1}\right)
       -\frac{2\one_{\{H=1\}}}{v-1}.
\end{equation}
For each $\eta>0$ there is a constant $C_\eta$ such that
\begin{equation}\label{eq:vertical}
 |D_\beta(-\eta+it,b/H)|\ll_\eta H^{1+2\eta}(1+|t|)^{C_\eta}
\end{equation}
uniformly in $b,H$ and $t\in\RR$.
\end{lemma}

\begin{proof}
Write $Z_j(v)=\zeta(v,j/H)$ for the Hurwitz zeta function. Grouping
the two divisor variables by residue classes gives
\begin{align}
 D_\beta(v,b/H)
 &= H^{-2v}\sum_{j,k=1}^H e(bjk/H)Z_j(v)Z_k(v) \notag\\
 &\quad -2 H^{-v}\sum_{j=1}^H e(bj/H)Z_j(v)+e(b/H).
 \label{eq:hur}
\end{align}
Each $Z_j$ has a single simple pole of residue one at $v=1$.
The sum of $e(bjk/H)$ over $k$ is zero unless $j=H$, in which
case it is $H$. Thus the double sum before multiplication by
$H^{-2v}$ has polar terms $H/(v-1)^2+2H\gamma/(v-1)$, since
$Z_H=\zeta$. The single sum contributes a pole only for $H=1$.
Expanding $H^{-2v}$ proves \eqref{eq:pole}.

On $\Re v=-\eta$, the Hurwitz Fourier formula
\cite[Eq.~25.11.9]{DLMF} reads
\[
 Z_j(v)=\Gamma(1-v)\sum_{\ell\in\ZZ\setminus\{0\}}
             (2\pi i\ell)^{v-1} e(\ell j/H)
\]
with principal powers. Stirling's bound makes the absolute value of
each Fourier coefficient at most
$C(1+|\Im v|)^{1/2+\eta}|\ell|^{-1-\eta}$, since the exponential
factor from the power is at most $\exp(\pi|\Im v|/2)$.
The series converges absolutely, including at $j=H$. For each pair of
frequencies $\ell,\ell'$ we have
\[
 \left|\sum_{j,k=1}^H e\left(\frac{bjk+\ell j+\ell' k}{H}\right)\right|=H.
\]
Indeed, summation over $k$ forces $bj\equiv-\ell'\pmod H$, which picks
out one $j$. The corresponding single sum has modulus at most $H$.
Substitution in \eqref{eq:hur} gives \eqref{eq:vertical}.
\end{proof}

\begin{proposition}\label{prop:rational}
Fix $0<\eta<\min(1,r-2)$. Let $b/q$ be reduced with $q\ge1$ and put
\[
 H_m=\frac{q}{\gcd(q,m)},\qquad
 D_r=\frac{\Gamma(r)}{(2\pi)^r},\qquad
 C_r=\psi(r)+2\gamma-\log(2\pi).
\]
For all $T\ge1$ we have
\begin{align}
 T^{-r} L_r(b/q+i/T)
 &=D_r\sum_{m\ge1}\frac{1}{m^r}
   \left(\frac{\log(T/H_m^2)+C_r-\log m}{H_m}
                     -2\one_{\{H_m=1\}}\right)\notag\\
 &\quad+ O_{r,\eta}\left(\frac1q\left(\frac{q^2}{T}\right)^{1+\eta}\right).
 \label{eq:rational}
\end{align}
There exist $A_r\ge1$ and $c_r^*>0$ such that
\begin{equation}\label{eq:lower}
 T^{-r}\Re L_r(b/q+i/T)\ge c_r^*/q
       \qquad\text{for all }T\ge A_r q^2 .
\end{equation}
\end{proposition}

\begin{proof}
Reduce $mb/q=b_m/H_m$. With $(c)$ denoting the upward line
$\Re v=c>1$, Mellin inversion of the exponential gives
\begin{align*}
 &\sum_{n\ge1}\beta(n)n^{r-1}e(mnb/q)\exp(-2\pi mn/T)\\
 &\hspace{12mm}=\frac{1}{2\pi i}\int_{(c)}
  \Gamma(v+r-1)(2\pi m/T)^{-(v+r-1)}D_\beta(v,b_m/H_m)\dd v .
\end{align*}
Absolute convergence permits the interchange on $(c)$. Move the line
to $\Re v=-\eta$. Since $r-1-\eta>1$, the gamma factor has no poles
in the strip. For each fixed $H_m$ the Hurwitz functions in
\eqref{eq:hur} have polynomial growth as $|\Im v|\to\infty$ in this
strip, by Euler--Maclaurin summation with more than $1+\eta$
derivatives. Thus Stirling's estimate eliminates the horizontal sides.
On the new line \eqref{eq:vertical} bounds the integral uniformly by
\[
 O_{r,\eta}\left(H_m^{1+2\eta}(T/m)^{r-1-\eta}\right).
\]
Using \eqref{eq:pole}, the residue at $v=1$ equals
\[
 \Gamma(r)(2\pi m/T)^{-r}
 \left(\frac{\psi(r)-\log(2\pi m/T)+2\gamma-2\log H_m}{H_m}
                         -2\one_{\{H_m=1\}}\right).
\]
Writing $E_m$ for the integral on the new line and using $H_m\le q$, we obtain
\[
 T^{-r}\sum_{m\ge1}|E_m|\ll_{r,\eta} q^{1+2\eta}T^{-1-\eta}
       \sum_{m\ge1}m^{-(r-1-\eta)}
 \ll_{r,\eta}\frac{1}{q}\left(\frac{q^2}{T}\right)^{1+\eta}.
\]
This proves \eqref{eq:rational}.

For $T\ge q^2$, all terms $\log(T/H_m^2)$ are nonnegative. The term
$m=1$ alone supplies $q^{-1}\log(T/q^2)$ inside the sum. Since
$\one_{\{H_m=1\}}\le1/H_m\le m/q$, the total absolute contribution
of the remaining terms after removing these logarithms is at most
\[
 \frac1q\sum_{m\ge1}m^{1-r}(|C_r|+\log m+2)\ll_r \frac1q .
\]
Fix $\eta$ in terms of $r$. Increasing $A_r$ makes $D_r\log A_r$
larger than the sum of the constants in the last bound after multiplication
by $D_r$ and in the error of \eqref{eq:rational}. This proves
\eqref{eq:lower}.
\end{proof}

For fixed $q$, the coefficient of $\log T$ in \eqref{eq:rational} is
\begin{equation}\label{eq:coef}
 D_r\sum_{m\ge1}\frac{1}{m^rH_m}
 =\frac{D_r\zeta(r)}q\sum_{d\mid q}\frac{\varphi(d)}{d^r}>0 ,
\end{equation}
by $\gcd(q,m)=\sum_{d\mid q,\,d\mid m}\varphi(d)$, where $\varphi$ is
Euler's totient function. The term $-2\log H_m$ in the constant
coefficient is essential when $T$ is of order $q^2$.

\section{Transfer to the vertical line}

The proof of Theorem~\ref{th:main} uses a compact upper bound and
large values at a sequence of nearby points. We state the analytic
step separately.

\begin{lemma}\label{lem:transfer}
Let $G_T$, $T\ge2$, be holomorphic on $\HH$, and let $\alpha\in\RR$.
Suppose that for every compact $K\subset\HH$ and every $\epsilon>0$,
\[
 \sup_{\xi\in K}|G_T(\xi)|\ll_{K,\epsilon}T^{-\alpha+\epsilon}.
\]
Suppose further that $T_j\to\infty$, $|u_j|\le M$ with $u_j$ real, and
\[
 |G_{T_j}(u_j+i)|\ge T_j^{-\alpha+o(1)} .
\]
Then no $\sigma>\alpha$ satisfies
$\sup_{1/2\le v\le3/2}|G_T(iv)|\ll T^{-\sigma}$.
\end{lemma}

\begin{proof}
Assume this bound holds. On the rectangle $0\le u\le M+1$,
$1/2\le v\le3/2$, the harmonic function
\[
 h(u,v)=\frac{\sinh(\pi(M+1-u))}{\sinh(\pi(M+1))}
                 \sin(\pi(v-1/2))
\]
vanishes on three sides and belongs to $[0,1]$ on $u=0$. At height
$v=1$ it is at least $\rho=\sinh(\pi)/\sinh(\pi(M+1))>0$ for
$0\le u\le M$. The subharmonic maximum principle applied to
$\log|G_T|$ gives throughout the rectangle
\[
 \log |G_T(u+iv)|
 \le C_\epsilon+
 \bigl((-\alpha+\epsilon)(1-h(u,v))-\sigma h(u,v)\bigr)\log T.
\]
Indeed the right side dominates the boundary data on all four sides
when $C_\epsilon$ is large enough. On the reflected rectangle use
$h(-u,v)$. For $0<\epsilon<\rho(\sigma-\alpha)/2$, the exponent
at $u_j+i$ is at most $-\alpha-\rho(\sigma-\alpha)/2$,
contradicting the lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Set $\alpha=1/\mu(x)$ and $G_T(\xi)=T^{-r}L_r(x+\xi/T)$.
Proposition~\ref{prop:upper} gives the upper bound in \eqref{eq:main}
and the compact estimates of Lemma~\ref{lem:transfer}.

Choose reduced fractions $b_j/q_j$ with $q_j\to\infty$ such that
\[
 \Delta_j=|x-b_j/q_j|\le q_j^{-2},\qquad
 \frac{\log(1/\Delta_j)}{\log q_j}\longrightarrow\mu(x).
\]
When $\mu(x)=2$, any sequence of continued fraction convergents
with increasing denominators has this property. For $\mu(x)>2$
use exponents approaching $\mu(x)$ from below, tending to infinity
when $\mu(x)=\infty$. For finite $\mu(x)$ the definition also bounds
the limsup of the displayed ratios by $\mu(x)$.

Take $T_j=A_r/\Delta_j$ and $u_j=T_j(b_j/q_j-x)$. Then $|u_j|=A_r$,
$T_j\ge A_rq_j^2$, and $\log q_j/\log T_j\to\alpha$.
By \eqref{eq:lower},
\[
 |G_{T_j}(u_j+i)|\ge c_r^*/q_j=T_j^{-\alpha+o(1)} .
\]
If the limsup in \eqref{eq:main} were strictly smaller than $r-\alpha$,
there would be $\sigma>\alpha$ with
$T^{-r}|L_r(x+i/T)|\ll T^{-\sigma}$ for all sufficiently large $T$.
Substituting $T/v$ for $T$ gives
$|G_T(iv)|\ll v^{\sigma-r}T^{-\sigma}$ uniformly for $1/2\le v\le3/2$.
Lemma~\ref{lem:transfer} excludes this bound.
\end{proof}

\section{Dilated divisor kernels and their finite parts}

We now recover the exponent for a family of Cauchy kernels. For
$w\in\CC\setminus\ZZ$ set
\begin{equation}\label{eq:B}
 B(w)=\sum_{n\ge1}\beta(n)
      \left(\frac1{w-n}+\frac1{w+n}\right).
\end{equation}
The paired summand is $O_K(\tau(n)n^{-2})$ locally uniformly in $w$ on
compact sets $K$ away from the poles. Thus $B$ is odd and meromorphic,
with real coefficients and residues $\beta(n)$ at both $n$ and $-n$.
It is regular at zero. Define
\begin{equation}\label{eq:W}
 \W_s(z)=-\sum_{q\ge1}q^{1-s} B(qz)
 \qquad (z\in\HH,\ \Re s>2).
\end{equation}
The factor $q$ comes from pulling the differential $-B(z)\dd z$ back
under $z\mapsto qz$, followed by weighting with $q^{-s}$.
In matrix notation, if $K(w)_{22}=-B(w-4)$ and
$\mathcal K_s(z)=\sum_{q\ge1}q^{1-s}K(qz+4)$, then
$\W_s=(\mathcal K_s)_{22}$. All formulas below concern this scalar
coefficient before any division by $2\pi i$.

\begin{theorem}\label{th:W}
The family $\W_s(z)$ has a meromorphic continuation in $s$ to $\CC$,
with a double pole at $s=2$ and simple poles at $1,-1,-3,\ldots$.
Write
\[
 W_s(z)=\FP_{v=s}\W_v(z)
\]
for the constant Laurent coefficient at fixed $z\in\HH$, with the
ordinary value taken at a regular parameter. For every real $s<0$,
put $r=2-s$. Then every irrational real $x$ satisfies
\begin{equation}\label{eq:Wmain}
 \limsup_{T\to\infty}\frac{\log |W_s(x+i/T)|}{\log T}
       =r-\frac1{\mu(x)}.
\end{equation}
\end{theorem}

\subsection{Meromorphic continuation}
Throughout this section $\Log$ denotes the principal logarithm and
powers are defined with it. Write
\[
 P(w)=\Log(-iw)+2\gamma-2,\qquad
 a_1=9/2,\qquad a_{2k+1}=2\ (k\ge1),\qquad a_{2k}=0\ (k\ge1).
\]

\begin{lemma}\label{lem:asym}
In every closed sector $\theta\le\arg w\le\pi-\theta$ with $\theta>0$
and for each integer $J\ge0$, as $|w|\to\infty$,
\[
 B(w)=-i\pi P(w)+\sum_{j=1}^{J}a_jw^{-j}
                     +O_{\theta,J}(|w|^{-J-1}).
\]
The lower half-plane expansion follows by conjugation.
\end{lemma}

\begin{proof}
For $1<c<2$ and $t>0$, Mellin inversion of $2/(1+u^2)$ gives
\[
 iB(it)=\sum_{n\ge1}\beta(n)\frac{2t}{t^2+n^2}
       =\frac1{2\pi i}\int_{(c)}
       \frac{\pi(\zeta(v)-1)^2}{\sin(\pi v/2)}t^{v-1}\dd v .
\]
Here the transform is $\pi/\sin(\pi v/2)$ by the beta integral,
and the Dirichlet series for $\beta$ is absolutely convergent on $(c)$.
The exponential decay of the integrand extends this identity to
$\Re t>0$ by analyticity. On each closed subsector the exponential
rate is at least $\pi/2-|\arg t|>0$. We can move the line to any
negative odd integer, using polynomial growth of $\zeta$ in fixed
vertical strips. At $v=1$ the residue is $\pi(\Log t+2\gamma-2)$.
At $v=0$ it is $9/(2t)$, since $\zeta(0)=-1/2$. For $k\ge1$ the
trivial zero $\zeta(-2k)=0$ gives residue $2(-1)^k t^{-2k-1}$ at
$v=-2k$. Choose the new line to the left of $-J$ and set $w=it$.
The resulting powers of $w$ have the stated coefficients.
\end{proof}

The lemma gives local uniform convergence of \eqref{eq:W} for $\Re s>2$.
For $\Re s>1-J$, subtracting $J$ powers gives the continuation
\begin{align}
 \W_s(z)
 &= i\pi\bigl(-\zeta'(s-1)+P(z)\zeta(s-1)\bigr)
       -\sum_{j=1}^J a_j z^{-j}\zeta(s+j-1) \notag\\
 &\quad-\sum_{q\ge1}q^{1-s}
 \left(B(qz)+i\pi P(qz)-\sum_{j=1}^J a_j(qz)^{-j}\right).
 \label{eq:continue}
\end{align}
Indeed $P(qz)=P(z)+\log q$, and the last sum converges normally on
the indicated half-plane, locally uniformly in $z\in\HH$.
These formulas agree on their overlaps. At $s=2$ the principal part
is $i\pi((s-2)^{-2}+P(z)(s-2)^{-1})$. At $s=2-j$ for positive
odd $j$ the residue is $-a_j z^{-j}$. In taking the finite part at
such a pole one replaces the corresponding $\zeta(1)$ in
\eqref{eq:continue} by $\gamma$. This proves the continuation assertion
and fixes the normalization even at negative odd parameters.

\subsection{A local Lambert series representation}

\begin{lemma}\label{lem:local}
For a compact interval $I\subset(0,\infty)$ there is an open complex
neighborhood $V$ of $I$ and a function $A_s(z)$, meromorphic in $s$
with holomorphic Laurent coefficients on $V$, such that for $z\in V\cap\HH$
\begin{equation}\label{eq:local}
 \W_s(z)= A_s(z)+2\pi i z^{s-2} L_{2-s}(-1/z).
\end{equation}
Consequently, for real $s<0$ and $r=2-s$,
\[
 W_s(z)=A_s^0(z)+2\pi i z^{-r}L_r(-1/z),\qquad
 A_s^0(z)=\FP_{v=s} A_v(z).
\]
The background term $A_s^0$ is bounded on a smaller neighborhood of $I$.
\end{lemma}

\begin{proof}
Choose $0<\theta<\pi/4$ and take $V$ relatively compact in the sector
$|\arg z|<\theta/2$, away from zero. Choose $0<b<1$ with
$b\sup_V|z|<1/2$. For $\Re s>2$ and $z\in V\cap\HH$ integrate
\[
 -\pi\cot(\pi t)t^{1-s} B(tz)
\]
around the positively oriented boundary of
$b\le |t|\le R$, $|\arg t|\le\theta$, dividing by $2\pi i$.
At positive integers $q$ the residues are $-q^{1-s}B(qz)$.
At $t=n/z$ for $n\ge1$ they are
$-\pi z^{s-2}\beta(n)n^{1-s}\cot(\pi n/z)$.
These sets are disjoint, and the negative poles of $B$ are outside
the sector.

For each fixed $z$ choose $R\to\infty$ a fixed positive distance
from both $\ZZ$ and $\{n/|z|:n\ge1\}$. Such a choice is possible
since each unit interval meets a bounded number of these points.
The cotangent is then bounded on the outer arc. There we also have
$B(tz)\ll_{z,\epsilon} R^\epsilon$ for every $\epsilon>0$.
Indeed, the elementary divisor bound
$\tau(n)\ll_\epsilon n^{\epsilon/2}$ follows by bounding each
prime-power factor $k+1$ by $p^{k\epsilon/2}$ for large primes
and allowing constants for the finitely many smaller primes.
For $n\le 2R|z|$, the reverse triangle inequality bounds each reciprocal
in \eqref{eq:B} by $\bigl|R\,|z|-n\bigr|^{-1}$. The resulting sum is
$O_{z,\epsilon}(R^{\epsilon/2}\log(2R))$. For larger $n$ the paired
reciprocals are $O_z(R/n^2)$, giving $O_z(\log(2R))$ in total by
the divisor summatory bound. Taking $\epsilon<\Re s-2$ shows that
the integral on the outer arc tends to zero.

Let $I_s(z)$ denote the remaining integral along the two rays and
the inner arc, including the factor $1/(2\pi i)$. The residue identity
and $\cot(\pi u)=i+2i/(e(u)-1)$ give
\[
 \W_s(z)=I_s(z)+i\pi z^{s-2}(\zeta(s-1)-1)^2
              +2\pi i z^{s-2} L_{2-s}(-1/z).
\]
Here $\Im(n/z)<0$ implies $(e(n/z)-1)^{-1}=\sum_{m\ge1}e(-mn/z)$,
and all sums used at this stage converge absolutely.

For $z$ throughout $V$, the inner arc and the two rays avoid all
poles. On the rays, $tz$ lies in fixed closed upper and lower sectors
respectively. The cotangent tends exponentially to $-i$ on the upper
ray and $i$ on the lower ray. By Lemma~\ref{lem:asym}, after
parametrizing by $u=|t|$ and including $\dd t$, the integrand on
$u\ge1$ is a linear combination of
\[
 u^{1-s}\log u,\qquad u^{1-s-j}\quad(0\le j\le J)
\]
times $\dd u$, up to $O(u^{-\Re s-J})\dd u$ as $u\to\infty$.
The coefficients are holomorphic in $z$ on $V$ and entire in $s$,
and the error is uniform on compact sets of the parameters. The integrals
of the displayed functions from $1$ to infinity continue as
$(s-2)^{-2}$ and $(s+j-2)^{-1}$, respectively. Subtraction for
arbitrary $J$ continues $I_s(z)$ meromorphically, with Laurent
coefficients holomorphic across $I$. The same holds for
$A_s=I_s+i\pi z^{s-2}(\zeta(s-1)-1)^2$. The Lambert term is entire
in $s$ on $V\cap\HH$, so taking constant Laurent coefficients proves
the last assertion.
\end{proof}

\subsection{The effect of the reciprocal map}

\begin{proof}[Proof of the growth assertion in Theorem~\ref{th:W}]
Let $x>0$ be irrational, $z=x+i/T$, and $u=-1/x$. Taylor expansion
gives
\[
 -1/z=u+\frac{i}{x^2T}+O_x(T^{-2}).
\]
Along the segment joining $-1/z$ and $u+i/(x^2T)$ the imaginary part
is comparable to $T^{-1}$. By \eqref{eq:abs}, the contribution of this
displacement to $L_r$ is $O_{x,r}(T^{r-1}\log(2T))$.
Using $z^{-r}=x^{-r}+O_{x,r}(T^{-1})$ in Lemma~\ref{lem:local} yields
\begin{equation}\label{eq:compare}
 W_s(x+i/T)=2\pi i x^{-r}L_r(u+i/(x^2T))
                  +O_{x,r}(T^{r-1}\log(2T)).
\end{equation}
We have $\mu(u)=\mu(x)$ since inversion takes a reduced fraction
near $x$ to a reduced fraction with comparable denominator and changes
distances by bounded factors in both directions. More explicitly,
constant factors in the approximation error are absorbed by decreasing
the exponent by an arbitrarily small amount. By Theorem~\ref{th:main}
the leading term on the right of \eqref{eq:compare} has limsup exponent
$r-1/\mu(x)\ge r-1/2$. The error has exponent at most $r-1$.
The triangle inequality gives the upper bound and the reverse triangle
inequality along a sequence approaching the larger exponent gives
the lower bound. Finally, oddness and conjugation symmetry yield
$\W_s(-\overline z)=-\overline{\W_{\bar s}(z)}$, first on the domain
of convergence and then by continuation. For real $s$ this symmetry
passes to $W_s$, proving \eqref{eq:Wmain} also for $x<0$.
\end{proof}

\begin{corollary}\label{cor:Wrat}
Fix real $s<0$ and put $r=2-s$. Let $I\subset(0,\infty)$ be compact. For reduced $a=p/d\in I$,
$p,d>0$, put $H_m=p/\gcd(p,m)$. Uniformly as $T\to\infty$,
\begin{align*}
 T^{-r}\Im W_s(a+i/T)
 &=2\pi D_r a^r\sum_{m\ge1}\frac{1}{m^r}
 \left(\frac{\log(a^2T/H_m^2)+C_r-\log m}{H_m}
                 -2\one_{\{H_m=1\}}\right)\\
 &\quad +O_{I,r,\eta}\left(
    \frac1p\left(\frac{p^2}{T}\right)^{1+\eta}
       +\frac{\log(2T)}{T}\right)
\end{align*}
for $0<\eta<\min(1,r-2)$. In particular, for some $A,c>0$ depending
only on $I,r$, the left side is at least $c/p$ whenever $T\ge Ap^2$.
\end{corollary}

\begin{proof}
The comparison \eqref{eq:compare} holds uniformly for $x=a\in I$,
since its derivation uses only compactness and analyticity. Apply
\eqref{eq:rational} at $-d/p$ with parameter $a^2T$ and take the
imaginary part after multiplication by $2\pi i a^{-r}$.
For $A$ sufficiently large, $a^2T\ge A_r p^2$, so \eqref{eq:lower}
gives a positive contribution of order at least $1/p$. The error in
the normalized comparison is negligible uniformly since
$\sup_{T\ge Ap^2} p\log(2T)/T\ll \log(2A)/A$ for $A\ge2$.
\end{proof}

\subsection{The logarithmic scale}
For $s=-2$ the exponent in \eqref{eq:Wmain} is $7/2$ when $\mu(x)=2$,
$15/4$ when $\mu(x)=4$, and $4$ when $\mu(x)=\infty$.
The logarithm in the rational expansion distinguishes Liouville
numbers from nonzero rationals at every parameter in Theorem~\ref{th:W}.

\begin{corollary}
For $r>2$, $s=2-r$ and $x\in\RR\setminus\{0\}$, one has
\[
 \lim_{T\to\infty}\frac{\Im W_s(x+i/T)}{T^r\log T}
 =\begin{cases}
 \displaystyle
 \frac{2\pi D_r |x|^r\zeta(r)}{|p|}
   \sum_{d\mid |p|}\frac{\varphi(d)}{d^r},
     &x=p/q\text{ in lowest terms},\\[6pt]
 0,&x\notin\QQ.
 \end{cases}
\]
\end{corollary}

\begin{proof}
By reflection it suffices to take $x>0$. For rational $x$, combine
\eqref{eq:coef} and Corollary~\ref{cor:Wrat}. Let $x$ be irrational
and put $u=-1/x$. For fixed $m$, choose a convergent of $mu$ with
denominator $h$. Lemma~\ref{lem:hyp} and the bounded geometric
sum for the correction from $\tau$ to $\beta$ give
\[
 \limsup_{Y\to\infty}\frac{1}{Y\log Y}
     \left|\sum_{n\le Y}\beta(n)e(mnu)\right|\ll\frac1h .
\]
Since $h$ can be arbitrarily large, the partial sums are $o(Y\log Y)$.
Partial summation against $t^{r-1}\exp(-2\pi mt/(x^2T))$ now gives
$o(T^r\log T)$ for this frequency. Indeed, beyond a fixed cutoff the
partial sums are bounded by an arbitrarily small multiple of $Y\log Y$,
while the contribution below the cutoff stays bounded.
Lemma~\ref{lem:abs} supplies a summable majorant $O_{x,r}(m^{-r})$
after normalization. Dominated convergence in $m$ and
\eqref{eq:compare} conclude the proof.
\end{proof}

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on the relation between rational approximation and the growth of complex functions that encode integer factorizations.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, checks, organization and preparation of the English manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}